\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfauthor={Peter Graham},pdftitle={Arbitrarily many independent order-25 classes in Tate--Shafarevich groups of elliptic curves over the rationals}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}
\usepackage[title]{appendix}
\newcommand{\Q}{\mathbf Q}\newcommand{\F}{\mathbf F}\newcommand{\Z}{\mathbf Z}
\DeclareMathOperator{\Sha}{Sha}\DeclareMathOperator{\Sel}{Sel}
\title{Arbitrarily many independent order-25 classes in Tate--Shafarevich groups of elliptic curves over the rationals}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 1, 2026\\[2pt] \small Zenodo archive: \url{https://doi.org/10.5281/zenodo.24702550}\\
\small \href{https://github.com/6/clank-lab/tree/order-25-twists-v1/results/order-25-twists/lean}{Lean development}}
\begin{document}\maketitle
\begin{abstract}
For every integer $m\ge1$ and $0<\varepsilon<1$, we construct infinitely many elliptic curves over the rationals with distinct $j$-invariants. For each fixed curve, its quadratic twist by $d$ has rank at most one and its Tate--Shafarevich group contains $(\Z/25\Z)^m$ on a set of lower density at least $1-\varepsilon$ among signed squarefree integers ordered by absolute value. The subgroup occurs with rank zero and finite 2-primary Tate--Shafarevich group on a set of lower density at least $1/2-\varepsilon$, and with finite full Tate--Shafarevich group on infinitely many analytic-rank-zero twists. Kloosterman and Schaefer obtained arbitrary multiplicity in Selmer groups, where classes can come from rational points. Fisher's example yields two independent order-25 classes in the Tate--Shafarevich group over the rationals. Here their number is unbounded. Two successive degree-five isogenies give a lower bound in terms of split multiplicative primes and rank. Smith's distribution of Selmer coranks bounds the rank for most twists.

This work has not yet been reviewed by experts. The proofs, Lean formalization, code, text and mathematical reviews were produced by AI models from OpenAI and Anthropic, working under the author's direction.
\end{abstract}

\section{Introduction}
For an elliptic curve $E/\Q$, the Tate--Shafarevich group $\Sha(E/\Q)$ classifies torsors under $E$ with a point over every completion of $\Q$. A nonzero class has no rational point. Write $E^d$ for the quadratic twist by $d$. For a set $D$ of signed nonzero squarefree integers its lower density is
\[
 \liminf_{T\to\infty}\frac{\#\{d\in D: |d|\le T\}}
 {\#\{d\in\Z:0<|d|\le T,\ d\text{ squarefree}\}} .
\]
\begin{theorem}\label{main}
For every integer $m\ge1$ and every $0<\varepsilon<1$, there are infinitely many elliptic curves $E/\Q$ with pairwise distinct $j$-invariants with the following properties for each fixed $E$. Write $A_d=\Sha(E^d/\Q)$.
\begin{enumerate}
\item On a set of lower density at least $1-\varepsilon$, $(\Z/25\Z)^m\hookrightarrow A_d$ and $\operatorname{rank}E^d(\Q)\le1$.
\item On a set of lower density at least $1/2-\varepsilon$, $(\Z/25\Z)^m\hookrightarrow A_d$, $\operatorname{rank}E^d(\Q)=0$, and $A_d[2^\infty]$ is finite.
\item For infinitely many $d$, $(\Z/25\Z)^m\hookrightarrow A_d$, $L(E^d,1)\ne0$, and $A_d$ is finite.
\end{enumerate}
\end{theorem}

The difficulty in passing from Selmer groups to $\Sha$ is visible in the exact sequence
\[
 0\longrightarrow E(\Q)/25E(\Q)\longrightarrow\Sel_{25}(E/\Q)
 \longrightarrow\Sha(E/\Q)[25]\longrightarrow0.
\]
An order-25 Selmer class can lose order on taking the quotient by rational points. Kloosterman and Schaefer constructed arbitrarily many independent order-25 Selmer classes as the curve varies \cite[\S5, Theorem 3 and Corollary 2]{KS}. Of exact-order growth in $\Sha$ they wrote ``we do not know how to prove in our cases, that the number of elements of order $N$ in the Shafarevich--Tate groups is getting arbitrarily large'' \cite[p.~150]{KS}. Their argument uses a rational point of order five on a kernel or its dual, a condition generally lost on twisting. Here we construct different base curves and prove arbitrary multiplicity in $\Sha$ for most twists of each.

For prime order, earlier Selmer-to-$\Sha$ arguments include Cassels for three \cite{CasselsVI}, B\"olling and Kramer for two \cite{Bolling,Kramer}, and Fisher's first proof of unbounded $\Sha[5]$ over $\Q$ \cite{Fisher01}. Matsuno's Theorem 5.1 treats primes $2,3,5,7,13$ over $\Q$ \cite{Matsuno}; his later Theorem 5.1 gives unbounded 25-rank over a fixed cyclic extension of degree 25 \cite{MatsunoII}. For order 25 over $\Q$, Fisher writes that the group in his Example 6 ``contains an element of order 25'' \cite[\S3.5, Example 6]{Fisher}. Two independent elements follow from his data: $\Sha[5]$ is two-dimensional and its Cassels--Tate pairing vanishes by Proposition 3.2(ii). Since $L(E,1)\ne0$ gives finite $\Sha$, the annihilator of $\Sha[5]$ under the pairing is $5\Sha$. Each basis element therefore lifts through multiplication by five.

The closest density precedent is Bhargava, Klagsbrun, Lemke Oliver and Shnidman's Theorem 1.3 \cite{BKLOS}: on a proportion at least $1-\varepsilon$ of twists of each of infinitely many geometrically distinct curves they obtain large $\Sha[3]$. Their Corollary 1.7 gives rank zero and at least 25 elements killed by five in a specified twist family. Shnidman and Weiss's Theorem 2.4 \cite{SW} gives the prime-order analogue of our lower bound from a Selmer ratio. Flynn and Shnidman obtain unbounded prime-rank in higher dimension, with a pairing interpretation by Fisher \cite{FS}.

Section~\ref{boundsec} proves, outside at most two squareclasses, that the number of order-25 cyclic factors in the isogeny kernel on $\Sha$ is at least $X(d)-3h-r-4$. Here $X(d)$ counts chosen primes at which the twist is split multiplicative, $h$ counts the remaining bad primes together with $2,3,5$, and $r$ is the rank. Section~\ref{basesec} constructs curves with many chosen primes and few other bad primes. Section~\ref{countsec} removes the twists with too few split primes and applies Smith's corank distribution \cite{Smith,SmithII} to the rest by subtracting the exceptional density. No independence between rank and splitting is needed.

Two unrefereed AI-produced manuscripts in the OpenAI mathematics catalog \cite{OAI} claim the Selmer converse at coranks zero and one (item 002) and Goldfeld's analytic-rank densities (item 006). If valid, the converse would also give finite full $\Sha$ on the corank sets used for parts (1) and (2), with the same lower densities. All three parts are independent of these claims. For part (3) we use classical nonvanishing and rank-zero finiteness.

\section{A lower bound for order-25 classes}\label{boundsec}
Let $E=E_0$ be the base curve and let $E_0\xrightarrow{\alpha}E_1\xrightarrow{\beta}E_2$ be degree-five isogenies over $\Q$ with cyclic composite $\phi=\beta\alpha$. Fix distinct primes $q_i\ge11$ at which the curves have multiplicative reduction and their three $j$-invariants have pole orders $n_i,5n_i,25n_i$, respectively. Put $U=\{2,3,5\}\cup\{q:q\text{ bad for }E_0,\ q\ne q_i\text{ for all }i\}$ and $h=|U|$. Let $X(d)$ count the $q_i$ of split multiplicative reduction after twisting.
\setcounter{lemma}{2}
\begin{proposition}\label{bound}
For every $d$ outside at most two squareclasses, put
$A=\ker(\Sha(E_0^d/\Q)\xrightarrow{\phi^d}\Sha(E_2^d/\Q))$ and $r=\operatorname{rank}E_0^d(\Q)$. Then
$\dim_{\F_5}5A\ge X(d)-3h-r-4$.
\end{proposition}
\setcounter{lemma}{0}
We first count classes in the isogeny Selmer group and then take the quotient by rational points.

Twist all three curves and arrows by $d$, suppressing the twist from the notation. Write $G=\Sel_\phi(E_0)$, $G'=\Sel_{\hat\phi}(E_2)$. For $\gamma:D\to D'$ write $\Sel_\gamma$ for its Selmer group and put
\[
 c_v(\gamma)=\frac{|\operatorname{coker}(\gamma:D(\Q_v)\to D'(\Q_v))|}
 {|\ker(\gamma:D(\Q_v)\to D'(\Q_v))|},\quad
 c(\gamma)=\prod_v c_v(\gamma),\quad b=\log_5 c(\beta).
\]

\begin{lemma}\label{torsion}
Outside at most two squareclasses $d$, $G[5]\simeq\Sel_\alpha$ and $G'[5]\simeq\Sel_{\hat\beta}$, and the four degree-five kernels have no nonzero rational points.
\end{lemma}
\begin{proof}
For $M=E_0[\phi]$ and $V=M[5]$, multiplication by five identifies $M/V$ with $V$. A twist multiplies the character on this Galois-stable subgroup of order five by its quadratic character, so at most one squareclass makes the character trivial. Omit it and the analogous squareclass for the dual chain. All four degree-five kernels and both cyclic kernels now have trivial groups of rational points. The map $H^1(\Q,V)\to H^1(\Q,M)$ is injective because $(M/V)(\Q)=0$. Multiplication by five on the latter cohomology factors through projection to $H^1(\Q,M/V)$, identification with $H^1(\Q,V)$, and this injection. Exactness identifies its five-torsion with the image of $H^1(\Q,V)$. Locally a Kummer image consists of the cohomology classes mapping to zero in the elliptic curve. For both $V$ and $M$ the target is $H^1(\Q_v,E_0)$, so a class for $V$ satisfies its condition precisely when its image for $M$ does, even if the local coefficient map has a kernel. Thus $G[5]\simeq \Sel_\alpha$ and, by reversing the chain, $G'[5]\simeq \Sel_{\hat\beta}$.
\end{proof}

Cassels's global Selmer-ratio formula \cite{CasselsVIII}, in the form of \cite[Proposition 2.1]{BKLOS}, applied to $\phi$ and $\alpha$, has no rational-torsion factors after these exclusions. Local ratios multiply under composition by the kernel--cokernel sequence. Dividing the two formulas and using $|5G|=|G|/|\Sel_\alpha|$ gives
\begin{equation}\label{ratio}
\dim_{\F_5}5G=b+\log_5|G'|-\dim \Sel_{\hat\alpha}
 \ \ge\ b+\dim \Sel_{\hat\beta}-\dim \Sel_{\hat\alpha}.
\end{equation}
Write $C=E_2[\hat\phi]$. The map $\hat\beta$ identifies $C/C[5]$ with $E_1[\hat\alpha]$ and multiplication by five identifies that quotient with $C[5]=E_2[\hat\beta]$. Thus the last two Selmer groups impose local conditions on a single module $V'=C[5]$.

\begin{lemma}\label{local}
With $U$ and the $q_i$ as above, the two dual Kummer images in $H^1(\Q_v,V')$ agree at every $v\notin U$. Moreover $b\ge X(d)-h-1$ and $\dim\Sel_{\hat\alpha}-\dim\Sel_{\hat\beta}\le2h+1$.
\end{lemma}
\begin{proof}
We compare the images prime by prime.
\begin{itemize}
\item At a good prime with unramified twist the images are both unramified cohomology. The kernels extend to finite \'etale groups, so integral points give unramified torsors. Conversely Lang's theorem on the special fiber and smooth lifting realize each unramified class. At a ramified twist of a good prime, inertia acts nontrivially by sign on both $V'$ and its Tate dual. Local duality and Euler characteristic give $H^1(\Q_q,V')=0$. At every such good prime $q\notin U$, whether the twist is ramified or unramified, $c_q(\beta)=1$ \cite[Lemma 2.8]{BKLOS}.
\item At a split chosen prime, the increasing pole orders identify the forward steps on the Tate curves as quotients by $\mu_5$. The dual maps are surjections induced by inclusions of period lattices, so both dual Kummer images vanish, and $c_q(\beta)=5$. At a nonsplit multiplicative prime the dual kernels have Frobenius $-1$ and the local ratios are one \cite[Lemma 2.7]{BKLOS}. The dual images therefore vanish, including when $q\equiv-1\bmod5$. At a ramified twist of a chosen prime both $V'$ and its Tate dual have nontrivial inertia, hence $H^1(\Q_q,V')=0$, and the forward ratio is one \cite[Lemma 2.7]{BKLOS}.
\end{itemize}
At $v\in U$ the local Euler characteristic and duality give $\dim H^1(\Q_v,V')\le 2+\mathbf1_{v=5}$. At infinity this cohomology vanishes. Restrict $\Sel_{\hat\alpha}$ to $\prod_{v\in U}H^1(\Q_v,V')$. By agreement outside $U$, its kernel lies in $\Sel_{\hat\beta}$, so the difference of their dimensions is at most $2h+1$. The kernel/cokernel definition gives $c_v(\beta)\ge1/5$ for $v\in U$, including $v=5$; the real factor is at least $1/5$ as well. The factors are five at the $X(d)$ split primes, one elsewhere outside $U\cup\{\infty\}$, and at least $1/5$ at the remaining $h+1$ places. Taking logarithms gives the asserted lower bound.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{bound}]
Lemmas~\ref{torsion} and~\ref{local} in \eqref{ratio} give $\dim 5G\ge X(d)-3h-2$. To pass to $A$, the global Kummer sequence maps $G$ onto $A$ with kernel $K=E_2(\Q)/\phi E_0(\Q)$. Since $\phi\hat\phi=[25]$, $K$ is a quotient of $E_2(\Q)/25E_2(\Q)$ and has at most $r+2$ generators. Thus $5G\cap K$, an elementary subgroup of $K$, has dimension at most $r+2$. The map $5G\to5A$ is onto with precisely this kernel, so
\begin{equation}\label{loss}
 \dim_{\F_5}5A\ \ge\ X(d)-3h-r-4 .
\end{equation}
The finite group $A$ has exponent dividing 25, so it contains $(\Z/25\Z)^{\dim 5A}$, and hence so does $\Sha(E_0/\Q)$ regardless of its finiteness.
\end{proof}

\section{Constructing the base}\label{basesec}
We need many primes of the type used in Proposition~\ref{bound}, with so few other bad primes that the term $3h$ costs less than the contribution of the split primes.
\setcounter{lemma}{3}
\begin{lemma}\label{base}
For every sufficiently large $k$ there is a cyclic chain over $\Q$ as in Section~\ref{boundsec}, with $k$ chosen primes in $[k^2,2k^2]$, $h=O(\log k)$, and $E_0(\Q)[2]=0$. The resulting bases have infinitely many distinct rational $j$-invariants.
\end{lemma}
\begin{proof}
Use Maier's degeneracy maps for $X_0(25)$ and $X_0(5)$ \cite[Tables 4--6]{Maier}. Let $t_{25}$ be his Hauptmodul (function-field generator) on $X_0(25)$. With $s=1/t_{25}$ set
\[
 f=1+5s+15s^2+25s^3+25s^4,\qquad x=1/(sf),\qquad y=f/s^5.
\]
Put $J_-(z)=(z^2+250z+3125)^3/z^5$ and $J_+(z)=(z^2+10z+5)^3/z$. Maier's $X_0(5)$ parametrization \cite[Table 4]{Maier} gives $J_-(z)$ and $J_+(z)$ as the $j$-invariants at the ends of a cyclic five-isogeny. Applying the two degeneracy maps, the successive invariants are $j_0=J_-(x)$, $j_1=J_+(x)=J_-(y)$, $j_2=J_+(y)$. Their poles at zero have orders $1,5,25$ with leading coefficient one. For integral $s>0$ and $q\ge11$ dividing $s$, the pole orders at $q$ are these integers times $v_q(s)$.

Take $E_0:Y^2=X^3+3cX+2c$ with $c=j_0/(1728-j_0)$. A pole forces $j_0$ to be non-CM. Between fixed isogenous non-CM curves the geometric homomorphisms form a rank-one lattice. Maps of the same degree to the specified geometric target therefore differ by sign. Since each target invariant is rational, this makes the successive kernels Galois-stable, and one can take the quotients over $\Q$. The composite kernel must be cyclic: the only other possibility is full five-torsion, whose quotient has $j_0$, whereas $j_2$ has a different pole order.

Writing $B=sf$ and $D=(1+250B+3125B^2)^3$, we have $j_0=D/B$, $c=D/(1728B-D)$ and $c+1=1728B/(1728B-D)$. The invariants of the model are $c_4=-144c$ and $\Delta=-1728c^2(c+1)$. At the chosen primes $c\equiv-1$, giving multiplicative reduction. All bad primes divide $H(s)=6DB(1728B-D)$. Impose $s\equiv1\bmod7$; then $j_0\equiv1$, $c\equiv3$ and the model is good at seven. Its two-division cubic reduces to $X^3+2X+6$, with values $6,2,4,4,1,1,3$ at $X=0,\ldots,6$ modulo seven. Reduction on two-torsion is injective, so $E_0(\Q)[2]=0$.

For each sufficiently large $k$ choose $k$ primes from $[k^2,2k^2]$ by the prime number theorem and put $P=\prod_i q_i$. Try $s=Pu$, $1\le u\le P$, with $Pu\equiv1\bmod7$. For every prime $q\le P$ away from $7P$ and the content of $H$, the polynomial $H(Pu)$ has at most $\deg H$ roots modulo $q$. Counting classes modulo $7q$ gives frequency $O_H(1/q+1/P)$ among the admissible $u$. Summing gives $O_H(\log\log P)$ other prime factors on average. Primes dividing the content and seven cost $O_H(1)$. Discarding the finitely many integer zeros, each $|H(Pu)|\ll_H P^{2\deg H}$ has only $O_H(1)$ prime factors exceeding $P$. Hence some choice has $h=O_H(\log\log P)=O_H(\log k)$. Each resulting $j_0$ has poles at at least $k$ different primes, so infinitely many distinct rational invariants occur.
\end{proof}

\section{Counting twists and obtaining finite groups}\label{countsec}
\begin{proof}[Proof of Theorem~\ref{main}]
Take the curves $E=E_0$ of Lemma~\ref{base}.
For fixed $E_0$ and $k$, finite Chinese-remainder counting and the squarefree sieve give independent split indicators at the chosen primes. Indeed $q_i\nmid d$ has probability $q_i/(q_i+1)$ and exactly half of its unit classes give a split twist. Thus $\mathbb E X=\sum_i q_i/(2(q_i+1))$ and $\operatorname{Var}X\le k/4$. Chebyshev gives density $O(1/k)$ for $X<k/4$.

Since $E_0(\Q)[2]=0$, Smith's Assumption 1.1(1) holds. By his Theorem 1.2 in Part I \cite{Smith}, deduced in Part II \cite[Theorem 2.14 and \S3]{SmithII}, the $2^\infty$-Selmer coranks zero and one each have density one half among all signed nonzero integers. To transfer these densities to squarefree twists, apply M\"obius inversion. For a square-invariant predicate with counting function $N(T)$ and density $\delta$, its squarefree count is $\sum_{n\le\sqrt T}\mu(n)N(T/n^2)$. The terms $n>M$ cost at most $2T\sum_{n>M}n^{-2}$. Taking first $T$ and then $M$ to infinity gives squarefree count divided by $2T$ tending to $\delta/\zeta(2)$. Relative squarefree density is therefore still $\delta$. The Kummer sequence bounds rank by corank; at corank zero it also gives finite $2$-primary $\Sha$ by cofiniteness.

Take arbitrarily large $k$ with $k/4-3h-5\ge m$ and the density of $X<k/4$ strictly below $\min(\varepsilon,1/2)$. Intersect $X\ge k/4$ first with corank at most one, then with corank zero. Subtracting the exceptional density and using \eqref{loss} proves the first two assertions of Theorem~\ref{main}. In particular the second intersection has positive lower density, so we may fix a twist $d_0$ there outside the two exceptional squareclasses to prescribe local conditions, even when $\varepsilon\ge1/2$.

By Monsky's two-parity theorem over $\Q$ \cite{Monsky}, also stated by Dokchitser and Dokchitser \cite[Theorem 1.4]{DD}, the root number of $E^{d_0}$ is $(-1)$ raised to its $2^\infty$-Selmer corank. That corank is zero, so the sign is $+1$. Modularity \cite{Wiles,TW,BCDT} associates to $E_0$ a self-dual cuspidal representation of $\mathrm{GL}_2$ with trivial central character in unitary normalization. Apply quadratic-twist nonvanishing of Friedberg and Hoffstein \cite[Theorem B(1)]{FH} in the local-prescription form of Anandavardhanan and Prasad \cite[Theorem 10.6]{AP}. Prescribe the character of $d_0$ at the chosen primes, the bad primes, $2,5$ and infinity, including any ramified components. This twist has the required sign. Infinitely many distinct quadratic characters with these components have nonzero central value. Their signed squarefree representatives preserve $X(d_0)$ and have analytic rank zero. The rank-zero theorem over $\Q$ gives algebraic rank zero and finite full $\Sha$. This is the consequence of auxiliary twist nonvanishing \cite{BFH,MM}, Gross--Zagier \cite{GZ} and Kolyvagin \cite{Kolyvagin} stated in \cite[Theorem 4.4]{Miller}. Removing the at most two exceptional squareclasses and applying \eqref{loss} proves the third assertion.
\end{proof}

\begin{appendices}
\section{Verification and reproducibility}
The proofs are in the \href{https://github.com/6/clank-lab/tree/order-25-twists-v1/results/order-25-twists}{Clank Lab repository}, under \path{results/order-25-twists}. The file \path{lean/Challenge.lean} states the two theorems below. The arithmetic interpretations of the groups, Cassels's identity, the identifications of Lemma~\ref{torsion}, and the local agreement in Lemma~\ref{local} are inputs to the formal arguments.

\smallskip\noindent\textbf{\texttt{Challenge.localComparison}.}
Let $G$ be a finite abelian group, $H$ and $L_v$ groups, $\rho_v:H\to L_v$ homomorphisms, and $C_v,D_v\le L_v$ subgroups that agree off a finite set $S$. Put $H_C=\bigcap_v\rho_v^{-1}(C_v)$ and define $H_D$ similarly. Assume $H_C,H_D$ and each $L_v$ for $v\in S$ are finite. Let $G'$ be a finite type and $b\in\Z$. Write $n=5^{\max(b,0)}$ and $e=5^{\max(-b,0)}$. The theorem proves
\[
 |G|\,|H_C|\,e=n\,|G[5]|\,|G'|,\quad |H_D|\le|G'|
 \quad\Longrightarrow\quad n\le |5G|\left(\prod_{v\in S}|L_v|\right)e .
\]
The first hypothesis is Cassels's ratio after Lemma~\ref{torsion}. The second follows from $H_D\simeq G'[5]$. This form permits negative $b$.

\begin{center}\small
\begin{tabular}{ll}
Lean variable or expression & Arithmetic meaning\\ \hline
\texttt{G}, \texttt{DualG}, \texttt{b} & $\Sel_\phi$, $\Sel_{\hat\phi}$, $\log_5 c(\beta)$\\
\texttt{H}, \texttt{L v}, \texttt{res v} & $H^1(\Q,V')$, $H^1(\Q_v,V')$, localization\\
\texttt{S}, \texttt{conditionA v}, \texttt{conditionB v} & $U$, dual $\hat\alpha$ and $\hat\beta$ Kummer images in $L_v$\\
\texttt{selmer res conditionA}, \texttt{selmer res conditionB} & $\Sel_{\hat\alpha}$ and $\Sel_{\hat\beta}$\\
\texttt{fiveTorsion G}, \texttt{fiveImage G} & $G[5]$, $5G$\\
\texttt{fiveNumerator b}, \texttt{fiveDenominator b} & $n$, $e$\\
\texttt{Q}, \texttt{q}, \texttt{q.ker} (second theorem) & $A$, $G\twoheadrightarrow A$, $K$\\
\end{tabular}
\end{center}

\noindent\textbf{\texttt{Challenge.quotientIntersection}.}
For a finite abelian group $G$ and a surjective homomorphism $q:G\to A$ to an abelian group, Lean proves $|5G|=|5A|\,|5G\cap\ker q|$. Proposition~\ref{bound} supplies the arithmetic bound on the intersection. Both formal theorems use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The toolchain is Lean 4.34.0. The Mathlib revision is listed below, followed by the commands to run from the result directory.
\begin{verbatim}
# Mathlib: 5ed2965256430c3649e86755f9576b54eca72435
(cd lean && lake build)
python3 checks/check_models.py --self-test
\end{verbatim}
The Python checker clears denominators in $J_+(x)=J_-(y)$, verifies the three pole orders and leading coefficients, the reduction modulo seven, and a split multiplicative specialization at 43. Its three negative tests perturb the middle identity, the final map and the two-division polynomial. The $X_0(5)$ parametrization is Maier's input. The specialization, density and analytic arguments are given in the text.
\end{appendices}

\end{document}